\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor,tikz,fancyhdr}
\definecolor{ink}{HTML}{143B53}
\definecolor{teal}{HTML}{00675E}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={}}
\newcommand{\PalomarID}{}
\newcommand{\supp}{\mathcal S}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\scope}{\par\smallskip\noindent\textbf{\color{teal}Formal scope.} }
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\vspace{-3em}\color{ink}\bfseries\Large Complete-Data Two-Star Homoplasy in Polynomial Time:\\[5pt]
\large Forced Closure, Compatible-Clade Grafting,\\ and Certified Clade Queries}
\author{}
\date{}
\begin{document}
\maketitle
\vspace{-3.5em}
\begin{abstract}
Sashittal et al.\ ask in \emph{Startle} how hard it is to decide whether a $k$-star homoplasy tree exists. We treat complete data with at most two irreversible gains per nonzero state per site. We decide in polynomial time whether a tree can omit one specified clade while retaining all prescribed clades. On feasible inputs, testing both presence and omission identifies forced, optional and forbidden clades. When a clade crosses a support, the intersection and the rest of the support must both be clades. Grafting explains why we may commit to any merge that survives these implications and respects the omission. For ordinary feasibility, a counting test either rejects the instance or reduces $m$ distinct supports to at most $2m$ taxa. Lean~4 verifies the tree interpretation, the decisions, a certificate checker and polynomial bounds on set operations and bit scans.
\end{abstract}

\section{The existence question}
In lineage tracing, two cells can share an edit because they inherited it from a common ancestor or because it arose twice. Can we explain all the edits on a single tree without knowing which explanation applies at each site?

In the $k$-star homoplasy model of \emph{Startle}~\cite{startle}, each site starts at zero. A change from zero to a nonzero state $s$ along an edge is a \emph{gain}. All leaves below that edge retain $s$. Each nonzero state can arise at most $k$ times per site. Sashittal et al.\ ask how hard it is to recognize such trees. We take $k=2$ and a complete matrix $M$ of $n$ taxa by $c$ sites. Missing entries, larger budgets and minimizing the number of gains remain outside our result.

A \emph{clade} consists of all leaves below one vertex. For each site and observed nonzero state, its carriers form a \emph{support}. There are at most $nc$ distinct supports, since each needs at least one matrix entry. This yields the following set problem.

\begin{theorem}[Complete data]\label{thm:main}
Given $m$ subsets of an $n$-element set with $n>0$, one can decide in polynomial time whether each is the union of at most two clades of a common rooted tree. One may prescribe clades and forbid one clade. Either answer has a polynomial-size certificate.
\end{theorem}

\paragraph{Why can we commit to a merge?}
A large support has exponentially many ways to split in two. We grow the tree from the leaves, trying unions of two current clades. Two facts let us commit to the first successful trial without backtracking.

\smallskip\noindent\textbf{Safety.} A proposed merge may force further clades. If a solution respecting the omission exists and closure produces neither a conflict nor the forbidden clade, we can reshape a solution to include every new clade (Sections~2--3).

\smallskip\noindent\textbf{Progress.} Whenever a solution exists, any one support still lacking a cover contains a pair of current clades that can safely merge (Section~4).

\paragraph{Relation to prior work.}
The mixed model in the 1-Dollo formalization~\cite{mixed} permits two gains without loss and lets single-gain columns prescribe clades. The companion paper \href{https://github.com/lixiviant-ai/palomar-star-homoplasy/tree/ffc9141e39ed8c2d46fa5a5bf3c7d37b4dee593e}{\emph{The Complexity of $k$-Star Homoplasy}} treats missing data and other budgets. Here we give a self-contained proof, forbid one clade, classify clades, reduce repeated rows and verify search costs. Section~8 maps the results to Lean.

\newpage
\section{From characters to forced splits}\label{sec:set}
Let $X$ be the taxon set and $\supp$ the family of supports. Two sets $A,B$ are \emph{compatible} if disjoint or nested. They \emph{cross} if all three regions $A\cap B$, $A\setminus B$ and $B\setminus A$ are nonempty. A \emph{hierarchy} on $X$ is a pairwise compatible (laminar) family of nonempty subsets of $X$ containing every singleton and, when nonempty, $X$. Its members are clades. The inclusion tree joins each proper clade to its smallest strict superset. Conversely the descendant sets of a rooted tree form a hierarchy. For $X=\varnothing$ the empty family suffices.

A hierarchy \emph{covers} $S$ if $S$ is empty or $S=A\cup B$ for two of its members, possibly equal. For nested pieces we may keep just the larger one. Thus a nonempty support uses one clade or two disjoint clades. A hierarchy covering every support is a \emph{realization}, also called a witness.

\paragraph{Why the set problem is equivalent.}
For $n>0$, attach a stem from an all-zero ancestor to the root of the tree (the \emph{crown}). This lets one gain reach all taxa. For a site $j$ and observed state $s\ne0$, let
\[
 S_{j,s}=\{x\in X:M_{xj}=s\}.
\]
Each gain of $s$ contributes its entire descendant clade to $S_{j,s}$. Conversely, every carrier descends from a gain, so at most two gains give a cover.

To see why a cover suffices, label each vertex by the common state of its descendant leaves if they agree, and by zero otherwise. This gives the observed labels at the leaves, and any nonzero label persists down the tree.

Consider a gain of $s$ entering a vertex $v$ and choose a leaf $x$ below $v$. The clade covering $x$ in our cover of $S_{j,s}$ must start at or below $v$. If it started strictly above $v$, the parent of $v$ would already carry $s$. Distinct gains cannot occur on one path, so each needs a different covering clade. There are at most two. The same labeling rule works independently at every site on this one tree.

\begin{lemma}[Forced split]\label{lem:split}
Suppose a laminar family covers $S$ and contains a clade $F$ crossing $S$. Then the two cover pieces are exactly $S\cap F$ and $S\setminus F$.
\end{lemma}
\begin{proof}
Any piece straddling $F$ must contain $F$ by compatibility. This is impossible since $F\setminus S$ is nonempty. Both sides meet $S$, leaving exactly one piece on each side.
\end{proof}

For a family $H$ of required clades, write $\cl(H)$ for the least family containing $H$ and closed under
\[
 F\in H,\quad S\in\supp,\quad S\text{ crosses }F
 \quad\Longrightarrow\quad S\cap F,\ S\setminus F\in H .
\]
Applying the rule until no new clade appears is called \emph{saturation}. Call $H$ \emph{closed} if $\cl(H)=H$. Closure is monotone. If $H\subseteq H'$, we can replay each split from $H$ starting with $H'$, so $\cl(H)\subseteq\cl(H')$. Every realization containing $H$ contains $\cl(H)$. For laminar $H$, Lemma~\ref{lem:split} gives a useful stopping test. The family is closed exactly when every support still lacking a cover is compatible with every member. Section~7 shows how one split can trigger another.

\paragraph{Why two?}
For $F=\{a,b,z\}$ and $S=\{a,b,c,d\}$, the three pieces $\{a\},\{b\},\{c,d\}$ coexist with $F$ without requiring $\{a,b\}$. Thus the rule already fails at budget three.
\scope \code{tree_iff_realizes} proves the equivalence and \code{saturate_spec} checks closure.

\newpage
\section{Why closure makes a choice safe}\label{sec:extension}
Suppose a trial has passed the closure test. A particular solution might disagree with our choice. Can we rearrange that tree to respect the choice? First we insert a single clade $F$. We may also have to keep a specified nonempty set $Q$ from becoming a clade.

\begin{lemma}[Grafting]\label{lem:graft}
Suppose $L$ realizes a family of supports all compatible with a nonempty $F\subseteq X$. There is a realization containing $F$ and every old clade compatible with $F$. If $Q\notin L$ and $Q\ne F$, the new realization can omit $Q$ as well.
\end{lemma}
\begin{proof}
Choose a leaf $r\in F$. Imagine removing the other leaves of $F$ from the tree and grafting all of $F$ back at $r$'s position. Inside $F$, retain every old clade contained in $F$. The picture shows what happens to the two pairs when $F=\{a,b\}$ and $r=a$.
\begin{center}
\begin{tikzpicture}[x=.88cm,y=.66cm,ink,line width=.8pt,every node/.style={font=\small}]
\draw (1.5,2)--(.5,1.12)--(0,0) (.5,1.12)--(1,0)
 (1.5,2)--(2.5,1.12)--(2,0) (2.5,1.12)--(3,0);
\foreach \i/\v/\col in {0/a/teal,1/c/ink,2/b/teal,3/d/ink}
 \node[below,text=\col] at (\i,0) {$\v$};
\draw[->,teal,thick] (3.55,1)--(5.25,1) node[midway,above,font=\footnotesize] {graft at $a$};
\draw (7.5,2)--(6.75,1.28)--(6.5,.64) (6.75,1.28)--(8,0) (7.5,2)--(9,0);
\draw[teal,thick] (6,0)--(6.5,.64)--(7,0);
\node[left,teal] at (6.45,.74) {$F$};
\foreach \i/\v/\col in {6/a/teal,7/b/teal,8/c/ink,9/d/ink}
 \node[below,text=\col] at (\i,0) {$\v$};
\end{tikzpicture}

{\small The clade $\{a,c\}$ expands to $\{a,b,c\}$, while $\{b,d\}$ shrinks to $\{d\}$.}
\end{center}
Formally, let $\pi_r$ send every taxon in $F$ to $r$ and fix the others. Include $F$, the retained inner clades and every nonempty inverse image of an old clade $A$,
\[
 q_r(A)=\pi_r^{-1}(A)=(A\setminus F)\cup
 \begin{cases}F & r\in A,\\ \varnothing & r\notin A.\end{cases}
\]
Inverse images preserve inclusion and disjointness, so the outer images are compatible with each other. Each contains all of $F$ or avoids it, hence is compatible with every inner clade. We retained the old clades inside $F$ directly. Those containing or avoiding $F$ are fixed by $q_r$. Thus every old clade compatible with $F$ survives, including all singletons and the root.

For $S\subseteq F$, the old cover pieces survive inside $F$. Otherwise $S$ contains or avoids $F$, so $q_r(S)=S$. Inverse images preserve unions, giving a cover again.

\emph{Choosing $r$ to avoid $Q$.} Retaining only existing inner clades matters here. Taking all intersections $A\cap F$ might create $Q$ inside $F$. Now only an outer image can introduce $Q$, ruling out both $Q\subsetneq F$ and a crossing with $F$.

In the two remaining cases, only clades $A$ with $A\setminus F=Q\setminus F$ could cause trouble. They share a nonempty outside part, so they form a chain. If it is empty, any $r$ works. Otherwise a single choice controls the entire chain.
\begin{itemize}\setlength\itemsep{2pt}
\item If $F\subsetneq Q$, the largest such $A$ misses some $r\in F$, or it would equal $Q$. Choose that $r$. Every image in the chain then omits $F$.
\item If $F\cap Q=\varnothing$, the smallest such $A$ meets $F$, or it would equal $Q$. Choose $r\in A\cap F$. Every image in the chain then contains $F$.\qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Extension]\label{thm:extension}
If a realization exists, every closed hierarchy $H$ extends to one. If a realization omitting $Q$ exists and $Q\notin H$, the extension can omit $Q$.
\end{theorem}
\begin{proof}
Temporarily discard all supports covered by $H$. Each remaining support is compatible with every member of $H$. Starting from the given witness, insert those members one by one by Lemma~\ref{lem:graft}. They are mutually compatible, so all survive. They supply the covers for the discarded supports. If the witness omits $Q$ and $Q\notin H$, each inserted $F$ differs from $Q$, so Lemma~\ref{lem:graft} preserves the omission throughout.
\end{proof}
\newpage
\section{Finding the next merge}\label{sec:algorithm}
A \emph{binary} hierarchy has two maximal proper subclades at each nonsingleton clade. These children partition the parent because the hierarchy contains all singletons. Clades with the same parent are siblings. We can refine any hierarchy to a binary one by repeatedly joining two children of a parent with at least three. Refinement keeps every existing cover.

\begin{lemma}[Refinement with one omission]\label{lem:refine}
A hierarchy omitting a nonempty $Q\subseteq X$ has a binary refinement omitting $Q$.
\end{lemma}
\begin{proof}
If a clade crosses $Q$, it survives every refinement and prevents $Q$ from appearing. Otherwise we first create such a crossing. Choose a minimal clade $A$ containing $Q$ and a maximal clade $B$ inside $Q$. The root and singletons guarantee both choices, with $B\subsetneq Q\subsetneq A$.

A clade strictly between $B$ and $A$ would meet $Q$ and be comparable with it. Since $Q$ is absent, this would contradict maximality of $B$ or minimality of $A$. Hence $B$ is a child of $A$. Join all the other children into $A\setminus B$. This new clade crosses $Q$ because it contains $Q\setminus B$ and $A\setminus Q$ but misses $B$. Now refine freely.
\end{proof}

\begin{lemma}[Local candidates]\label{lem:merge}
If a binary extension $L$ covers a support $S$ missed by $H$, then some two siblings of $H$ have union $D\subseteq S$ in $L\setminus H$.
\end{lemma}
\begin{proof}
Some cover piece lies outside $H$. Choose a smallest $D\in L\setminus H$ contained in $S$. Since $H$ contains every singleton, $D$ has two children in $L$. Both are smaller, hence in $H$.

Let $P$ be the smallest clade in $H$ containing $D$. Why are both children direct children of $P$ in $H$? An intervening clade would share a child with $D$, so the two would be nested in $L$. It cannot equal $D$ because $D\notin H$. Strictly inside $D$, it would separate the child from its parent in $L$. Strictly containing $D$, it would contradict the minimality of $P$.
\end{proof}

\paragraph{Decision rule.}
Start with singletons, the nonempty universe and any prescribed nonempty clades. Saturate by the forced split rule, rejecting a crossing between required clades or the appearance of a designated omission $Q$.
\begin{enumerate}
\item If the resulting hierarchy $H$ covers all supports, return it.
\item Try new unions of two disjoint members of $H$. For each, saturate a fresh copy of $H$ with the union added. Commit the first resulting family that is laminar and omits $Q$ if required. Return to step 1.
\item If all trials fail, reject. Lemma~\ref{lem:merge} allows restricting the trials to sibling unions contained in any one uncovered support.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:main}, including prescriptions and one omission]
On acceptance the final hierarchy covers every support. On a feasible input the initial saturation succeeds by Lemma~\ref{lem:split}. At every committed state, Theorem~\ref{thm:extension} gives a realizing extension respecting the omission if requested. Refine it and apply Lemma~\ref{lem:merge}. The resulting trial succeeds because every clade it forces belongs to that extension. Each commitment increases $|H|$. Section~5 bounds the work.
\end{proof}
Thus Theorem~\ref{thm:extension} explains why \emph{any} successful trial is safe. Lemma~\ref{lem:merge} explains why \emph{some} trial succeeds whenever a solution exists. We next arrange the trials so that no ordered pair is tested twice.

\newpage
\section{Cost and certificates}\label{sec:cert}
By monotonicity, a union that forces a conflict or the forbidden clade will always fail. A queue lets us test each pair just once. Appendix~A counts set operations and scans of $n$-bit vectors (masks), allowing full scans even on early exits.

\begin{theorem}[Operation count]\label{thm:cost}
With $n$ taxa, $m$ distinct supports and $p$ distinct prescribed clades, the queue algorithm accepts exactly when a realization meets the prescriptions and any requested omission. It uses at most
\[
  2048(2n+1)^3(m+n+p+1)\quad\text{set operations.}
\]
For $n\ge1$ this gives $O(n^4(m+n+p))$ bit steps in the word-scan model. The mask scans alone cost at most $32768(2n+1)^4(m+n+p+1)$.
\end{theorem}
\begin{proof}
A hierarchy with $n\ge1$ leaves and $i$ internal vertices has $n+i-1$ edges. Each internal vertex has at least two children, so $i\le n-1$. A laminar family of nonempty subsets thus has size at most $2n-1$, since we may add the root and singletons first. For $n=0$ it is empty.

\emph{One saturation.} Stack the required clades and mark all supports active. Pop a clade, skipping duplicates. Reject a conflict with an earlier insertion. Otherwise insert the clade, scan the active supports and, for each crossing, push both pieces and retire the support. Why can we retire $S$? Any later clade crossing $S$ and compatible with both pieces must contain one and avoid the other, by the argument of Lemma~\ref{lem:split}. The split is therefore unchanged. If either piece conflicts with a commitment, the trial rejects. Stack length plus twice the active count decreases at each pop.

\emph{A queue of pairs.} Saturate the initial family, rejecting a conflict or the forbidden clade. Queue all ordered pairs of the resulting hierarchy $H$. Skip unions already present. For each new union, saturate $H$ with that union added. Discard trials that force a conflict or the forbidden clade. On success replace $H$ by the new hierarchy $K$ and prepend
\[
  ((K\setminus H)\times K)\ \sqcup\ (H\times(K\setminus H)).
\]
These are precisely the pairs in $K^2\setminus H^2$. When the queue empties, check coverage once. Suppose a solution exists but the final hierarchy $H^*$ misses $S$. Extend $H^*$ to a binary witness $L$ respecting the omission. Lemma~\ref{lem:merge} gives $A,B\in H^*$ with $A\cup B\in L\setminus H^*$. Their pair was processed earlier and discarded. Yet $L$ contains the earlier hierarchy and $A\cup B$, hence every forced consequence of that trial. It could not have failed.

At most $(2n-1)^2$ pairs enter the queue for $n>0$. Each trial takes $O(n(m+n))$ set operations, giving $O(n^3(m+n+p))$ overall with setup. Appendix~A gives the full count.
\end{proof}

\paragraph{Independent verification.}
The decision procedure returns an answer and a charge. The checker takes separate evidence. For acceptance, supply the hierarchy. The checker finds covers by scanning pairs. For rejection, a \emph{trace} lists support--clade crossings. The checker verifies each crossing, adds both pieces and checks for a final conflict or forbidden clade.

One trace may refute the initial requirements. Otherwise supply a closed hierarchy that contains all prescribed clades, omits $Q$ if required and misses a support. Give a refuting trace for every new pair union. If a solution existed, grafting and refinement would give a witness containing one such union by Lemma~\ref{lem:merge}, contradicting its trace. Conversely, on rejection after initial closure, the final queue state supplies such a hierarchy. Earlier failures replay by monotonicity. Until a conflict, each productive split enlarges a laminar family, so $2n+1$ steps per trace and $4n^2+1$ traces suffice.

\scope For $c$ sites, \code{matrixScan_bound} counts at most $nc(1+n+nc)$ state tests and support comparisons for extraction.

\newpage
\section{Clade queries and mixed budgets}\label{sec:query}
A nonempty support can be explained by one gain precisely when it is a clade. Thus a mixture of one- and two-origin limits requires only one change to the input. Prescribe every nonempty support with a one-origin limit. Empty supports need no gains.

\begin{corollary}[Testing prescriptions]\label{cor:seeds}
On an already feasible instance, a family of nonempty prescribed clades is jointly attainable if and only if its forced closure with the initial hierarchy is laminar.
\end{corollary}
\begin{proof}
Any witness contains the closure by Lemma~\ref{lem:split}. Conversely the closure is a closed hierarchy, so Theorem~\ref{thm:extension} applies.
\end{proof}

On a known feasible instance, testing a whole batch of prescriptions takes just one saturation. No pair search is needed. If some supports have priority for a single origin, try them in priority order, keeping each successful addition. A failed addition stays impossible. This gives an inclusion-maximal selection, with no guarantee of maximum size or total weight.

\begin{theorem}[Single-clade classification]\label{thm:query}
On a feasible instance and for a nonempty $Q\subseteq X$, the following cases are exclusive and exhaustive. Each has a polynomially checkable certificate.
\end{theorem}
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Status of $Q$ & A witness contains $Q$ & A witness omits $Q$\\
\midrule
Forced & Yes & No\\
Optional & Yes & Yes\\
Forbidden & No & Yes\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
Use the same supports and background prescriptions in both tests. Require $Q$ in the first and forbid it in the second. Section~\ref{sec:cert} proves that each answer admits a certificate. Every witness either contains $Q$ or omits it. Feasibility therefore rules out two negative answers. For a singleton or the universe the omission test fails immediately.
\end{proof}

\paragraph{Why a second test is necessary.}
Write $ab$ for $\{a,b\}$, and similarly for triples. On four taxa $a,b,c,d$, take all four triples as supports. Pairing $a$ with $b$ and $c$ with $d$ works, as does pairing $a$ with $c$ and $b$ with $d$. Thus $ab$ is optional. In contrast, $abc$ is forbidden. Its crossings with $abd$ and $acd$ would force the incompatible clades $ab$ and $ac$.

\paragraph{A forced clade that closure misses.}
Now take five taxa $a,b,c,d,e$ and just three supports $abc,abd,abe$. The root and singletons cross nothing, so initial closure adds nothing. Yet $ab$ is forced. Suppose it were absent. No support could itself be a clade, since crossing it with either other support would force $ab$. To cover $abc$ we would then need $ac$ or $bc$. By symmetry take $ac$. Its crossings with $abd$ and $abe$ force $bd$ and $be$, which cross each other.

The root, singletons and $ab$ already suffice, and we can also add $cd$. Thus $ab$ and $cd$ both pass the presence test. Only $cd$ passes the omission test.

\scope Lean calls the optional case \code{Alias}. The theorem \code{query_correct} treats the unseeded case. With prescriptions, run both tests on the same feasible family.

\newpage
\section{Two examples and a size reduction}\label{sec:examples}
\paragraph{A clade absent from the columns.}
One split can force the next. Require a single origin for $P$. The diagram shows a witness with the stem omitted.

\begin{center}
\begin{minipage}[c]{.32\linewidth}
\centering
\begin{tabular}{@{}c@{\quad}cccc@{}}
\toprule
Cell & $P$ & $A$ & $B$ & $C$\\
\midrule
0 &1&0&1&0\\
1 &1&1&1&0\\
2 &0&1&1&1\\
3 &0&1&0&1\\
4 &0&0&1&1\\
5 &0&0&0&0\\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.62\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,ink,line width=.8pt,every node/.style={fill=white,inner sep=3pt}]
\draw (2.6,3.5) -- (1.3,2.25) -- (.65,1.15) -- (0,0)
(.65,1.15) -- (1.2,0)
(1.3,2.25) -- (2.4,0)
(2.6,3.5) -- (4.2,2.25) -- (3.6,0)
(4.2,2.25) -- (4.8,0)
(2.6,3.5) .. controls (6,3.5) and (6,3) .. (6,0);
\node at (2.6,3.5) {$X$};
\node[text=teal] at (1.3,2.25) {$\{0,1,4\}$};
\node at (.65,1.15) {$P$};
\node[text=teal] at (4.2,2.25) {$\{2,3\}$};
\foreach \i/\j in {0/0,1/1,2/4,3/2,4/3,5/5}{\node at (1.2*\i,0) {$\j$};}
\end{tikzpicture}
\end{minipage}
\end{center}

Here $P=\{0,1\}$, $A=\{1,2,3\}$, $B=\{0,1,2,4\}$ and $C=\{2,3,4\}$. First $A$ crosses $P$, forcing $\{1\}$ and $\{2,3\}$. Then $B$ crosses $\{2,3\}$, forcing $\{2\}$ and $\{0,1,4\}$. The latter clade never appears as a column. Finally $C$ crosses $\{0,1,4\}$, giving the remaining cover. In full,
\[
 A=\{1\}\sqcup\{2,3\},\qquad
 B=\{2\}\sqcup\{0,1,4\},\qquad
 C=\{2,3\}\sqcup\{4\}.
\]
Here $\sqcup$ denotes disjoint union. Every witness containing $P$ must contain both highlighted clades. In particular, the second forced split depends on a consequence of the first.

\paragraph{A short refutation.}
There is a useful counting test before any search. If $m$ supports have covers, there are at most $2m$ distinct nonzero rows in their binary incidence matrix. Indeed, collect the at most $2m$ clades used in the covers. Each taxon with a nonzero row belongs to a smallest collected clade. All other collected clades containing that taxon are ancestors of this one. This determines the row because each support is the union of its collected pieces.

For instance, consider the supports
\[
 \{0,2,4,6\},\qquad \{1,2,5,6\},\qquad \{3,4,5,6\}.
\]
The seven rows are the seven distinct nonzero binary triples. Six available clades cannot distinguish all seven, so budget two fails. At budget three, use the disjoint pairs $\{0,6\}$, $\{1,2\}$ and $\{3,4\}$. Each support has one of these pairs and two singletons as its cover.

\begin{corollary}[A kernel for ordinary feasibility]\label{cor:kernel}
Reject if more than $2m$ distinct nonzero rows occur. Otherwise discard all zero rows and keep one taxon per distinct nonzero row. The reduced instance is feasible exactly when the original is.
\end{corollary}
\begin{proof}
Intersect each clade with the retained set and discard empty intersections. This preserves laminarity and restricts every cover. Conversely, replace each representative throughout a reduced hierarchy by its entire row class. These disjoint classes preserve nesting, disjointness and unions, recovering every support. Add all singletons and the nonempty universe, leaving zero rows outside the expanded clades. This also works if no rows survive.
\end{proof}
After reduction, the search takes $O(m^4)$ set operations for $m\ge1$, regardless of the original taxon count. This applies only to ordinary feasibility. Clade constraints can distinguish taxa with identical rows.

\newpage
\section{Formal scope}\label{sec:formal}
Lean~4~\cite{lean} checks the results below in \code{StarHomoplasyK2}. The \href{https://github.com/lixiviant-ai/palomar-complete-two-star/tree/a73af0eff2417b52a2cea375e0af256bc1469f64}{source repository} lists the 34 compared statements. The final row is a supplementary library theorem.

\paragraph{Two size bounds serve different purposes.}
To prove termination, the basic search uses a simple bound. Record one taxon and the size of each clade. Clades with the same record intersect and have equal size, so they coincide. Thus $n(n+1)+1$ steps suffice for each growing loop. The queue analysis uses the sharper $2n-1$ bound for $n>0$ to control the number of pairs.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Paper & Library declaration & Mathematical content\\
\midrule
\S2 & \code{tree_iff_realizes} & Trees and their clade families\\
\S2 & \code{saturate_spec} & Closure or conflict\\
Thm.~3.2 & \code{closed_family_safe} & Extension after closure\\
Thm.~3.2 & \code{closed_omit_safe} & Extension preserving omission\\
Lem.~4.1 & \code{binary_refinement_omit} & Binary refinement\\
Lem.~4.2 & \code{local_merge} & Siblings in one missed support\\
Thm.~1.1 & \code{complete_data_k2_decision} & Recognition\\
\S5 & \code{laminar_card_sharp} & Sharp hierarchy size bound\\
Thm.~5.1 & \code{measured_spec} & Decision and set-operation cost\\
\S5 & \code{certCheck_spec} & Evidence for either answer\\
Cor.~6.1 & \code{one_saturation} & Joint prescriptions\\
Thm.~6.2 & \code{query_correct} & Two tests for clade status\\
\S7 & \code{incidence_bound} & At most $2m$ nonzero row types\\
Cor.~7.1 & \code{compress_iff} & Reduction preserves feasibility\\
App.~A & \code{solveBits_spec} & Matrix decision and scan bounds\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{What is measured.}
For a nonempty taxon set and a list of distinct nonempty prescribed clades, \code{solveBits} and \code{solveMatrix} agree on whether an explaining tree meets the constraints. Charges refer to the model of Appendix~\ref{app:cost}.

\paragraph{Authorship and AI use.}
The contributor directed the research. GPT-6.3 Astra and Gemini Neon assisted with the proof, manuscript and Lean formalization. Independent human review of the formal statements has not been confirmed.

\ifx\PalomarID\empty\else\paragraph{Formal record.} Palomar identifier \PalomarID.\fi

\newpage
\appendix
\small
\section{The finite-set cost model}\label{app:cost}
Charge one unit for a list visit, elementary bookkeeping step, or comparison, inclusion, disjointness, union, intersection or difference on taxon sets. Charge family operations by scans. Inputs list distinct supports and distinct prescriptions in any order. For an upper bound we can charge the entire scan even if it stops early.

\paragraph{Saturation.}
Write $w=2n+1$ and $L=m+n+p+1$. Reject before saturation if the initial family has more than $2n$ members, since it cannot then be laminar. Every subsequent trial starts with at most $w$ requests. For $r$ requests the worklist charges $8(r+m+1)$ at entry and one at termination. Each pop costs $16(h+1)$ for a current family of size $h$, including membership, compatibility and insertion. A new member costs another $32(a+1)$ for $a$ active supports. This pays for two scans, producing pieces and retaining the compatible supports. Each support leaves the active list at most once, adding two requests. This gives at most $r+2m$ pops and at most $2n$ new members. Thus \code{worklist_spec} bounds one call by $512(n+1)(m+n+1)$, including rejection. Every returned member belongs to every model extending the requests. In particular, if the forbidden clade is returned the trial must fail.

\paragraph{Pair processing.}
If $t$ pairs remain, define the potential
\[
  t+(2n)^2-|H|^2.
\]
It is nonnegative and starts at $(2n)^2$ because initially $t=|H|^2$. The two rectangles partition $K^2\setminus H^2$, adding exactly $|K|^2-|H|^2$ pairs. Thus every pop decreases the potential by one. The extra fuel unit reaches the terminal scan. Each pair pays $32w^2$ in addition to any saturation. This covers computing the union, scanning for membership and omission, forming the difference of the two families by nested scans, and enumerating and prepending the rectangles.

\paragraph{Adding the charges.}
Setup pays $64wL$ for constructing the root and singletons, merging these with the given seed list, the initial tests and the first queue. Scan the seed list against the initial family, with no pairwise deduplication of the input. The last coverage test costs $8(m+1)w^2$. Put $T=32w^2+512(n+1)(m+n+1)$. The verified upper sum is
\[
   64wL + T + ((2n)^2+1)T + 8(m+1)w^2 \ \le\ 2048w^3 L .
\]
Here $T\le576wL$, since $w\le2L$, and $(2n)^2+1\le w^2$.

\paragraph{The mask implementation.}
\code{maskDecision} operates on $n$-bit words. One scan charges $16n+1$ for initialization and a constant allowance per pair of bits, including the carry. Compatibility takes three scans and splitting takes two. Membership takes $h$ scans and testing one cover takes $1+2h^2$. A pair step from $h$ members to $k$ pays $1+h+k+hk$ scans outside closure, even allowing a full difference scan on a discarded result. These counts fit the allowances above. \code{maskDecisionBits} adds the scan costs along the solver's path. By \code{maskDecisionBits_bound}, its charge is at most the solver charge times $16n+1\le16w$. This gives $32768w^4L$ without assuming a bound on a supplied trace.

\paragraph{Address accounting.}
How many bits do counters and indices need? Each input family lists distinct subsets of $X$, so $m,p\le 2^n$. Every integer up to the search allowance fits in $b=4n+20$ bits. In a random-access model reserving 64 scans of width at most $b$ per charged step, the total allowance is at most $2^{26}w^4L$. Lean checks comparison, increment, representability and the sum for traces satisfying that reservation. The reservation defines the bookkeeping model. The separate mask bound above measures the algorithm's own data scans. Neither bound measures a compiled memory allocator.
\end{document}